\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{problem}[theorem]{Problem}
\newcommand{\eps}{\varepsilon}
\newcommand{\fs}{f_{*}}
\title{Real and complex numbers with separated products}
\author{Esther Notik\\[2pt] {\small Independent researcher \textperiodcentered{} ORCID 0009-0005-4076-6531 \textperiodcentered{} esthnt@gmail.com}}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $F(x)$ be the largest number of real numbers in $[1,x]$ such that products $ab$ and $cd$ of two of them differ by at least $1$ whenever $\{a,b\}\ne\{c,d\}$, squares included. Erdős asked how large $F(x)$ is and had expected $o(x)$. R.~Alexander showed that $F(x)>x/(8e)$, and Erdős then asked for the limit of $F(x)/x$. We prove that, as $x\to\infty$,
\[ 1/\sqrt{2e}\le \liminf F(x)/x\le \limsup F(x)/x<0.82359, \]
so that the limit, if it exists, lies between $0.4288$ and $0.8236$. The same bounds hold if only four distinct numbers are compared. The ratios of the numbers are spaced like Farey fractions; combined with an averaging argument of Erdős and Turán, this gives the upper bound $\sqrt e/2=0.8243\ldots$, which has been verified in Lean. A weight that compares three consecutive ratios, together with the spacing of the products themselves, lowers it to $0.82359$. Erdős also asked the question for complex numbers $h_1,\dots,h_k$ with $|h_i|\le n$, and expected $k=o(n^2)$. This is false: we show that the largest $k$ lies between $0.8165n^2$ and $1.4923n^2$ for large $n$.
\end{abstract}

\noindent\textbf{Keywords.} Erdős problems; separated products; multiplicative Sidon sets; complex numbers; Farey fractions; packing; formal verification.

\noindent\textbf{Mathematics Subject Classification 2020.} Primary 11B83; secondary 11B30, 11N25, 52C15, 52C17.

\section{Introduction}

Call a finite set $A$ of real numbers \emph{admissible} if $|ab-cd|\ge1$ for all $a,b,c,d$ in $A$ with $\{a,b\}\ne\{c,d\}$ as unordered pairs. Here $a=b$ and $c=d$ are allowed. Let $F(x)$ be the largest size of an admissible subset of $[1,x]$. For integers the corresponding question, sets whose products of pairs are distinct, was settled up to a constant in the second term by Erdős \cite{Er38,Er69}: the largest size is $\pi(x)$ plus a quantity of order $x^{3/4}/(\log x)^{3/2}$; see \cite[p.~84]{EG}, \cite{LP} and \cite{Bl}.

For products of two, Erdős \cite[p.~131]{Er1} asked in 1973 what happens for real numbers, and could not prove that $F(x)=o(x)$; he repeated the question in 1977 \cite[p.~67]{Er2}. In fact $F(x)$ is of order $x$. Erdős and Graham \cite[p.~84]{EG} report that R.~Alexander proved $F(x)>x/(8e)$, and Erdős describes the construction, which exponentiates a Sidon set of integers, in \cite[p.~102]{Er3}. He adds that perhaps the limit of $F(x)/x$ exists, and asks for its value. The trivial upper bound is $\sqrt2\,x$: an admissible set with $n$ members has $n(n+1)/2$ products in $[1,x^2]$, and they are at least $1$ apart, so $n(n+1)/2\le x^2$.

Let $F_4(x)$ be the largest size when $|ab-cd|\ge1$ is required only for four \emph{distinct} members $a,b,c,d$. This is the version recorded at \cite{Bl}. Clearly $F(x)\le F_4(x)$.

\begin{theorem}\label{thm:real}
As $x\to\infty$, $1/\sqrt{2e}\le\liminf F(x)/x$ and $\limsup F_4(x)/x<0.82359$. Hence both $F(x)/x$ and $F_4(x)/x$ have all their limit points in $[1/\sqrt{2e},\,0.82359]=[0.4288\ldots,\,0.82359]$.
\end{theorem}

The lower bound is proved in Section~2. The upper bound is proved in two steps. Sections~3 and~4 give $\limsup F_4(x)/x\le\sqrt e/2=0.82436\ldots$, using only the spacing of the ratios of the numbers. Section~5 lowers this in three steps: to $0.82407$ by using the spacing of the products as well (Proposition~5.2), to $0.82386$ by a weight that compares three consecutive ratios (Proposition~5.5), and to $0.82359$ by combining the two (Proposition~5.6).

We do not prove that the limits exist. To our knowledge no upper bound better than the trivial one, and no lower bound better than $x/(8e)$, was known. Our search of the literature is not exhaustive.

Erdős \cite[p.~67]{Er2} asked the same question for complex numbers. Let $G(n)$ be the largest number of complex numbers $h_1,\dots,h_k$ with $|h_i|\le n$ such that $|h_ah_b-h_ch_d|\ge1$ whenever $\{a,b\}\ne\{c,d\}$. Trivially $G(n)=O(n^2)$, and Erdős wrote that $o(n^2)$ “is really certain”, but he could not prove it. This is not so.

\begin{theorem}\label{thm:complex}
As $n\to\infty$,
\[ C_0\le\liminf G(n)/n^2\le\limsup G(n)/n^2\le C_1, \]
where $C_0=(2\pi/\sqrt{21})\exp(-2\pi\sqrt3/21)=0.8165\ldots$ and $C_1=1.4922\ldots$ is the constant \textup{(6.3)} of Section~6.3.
\end{theorem}

The lower bound in Theorem~1.2 is proved in Section~6.1 and the upper bound in Sections~6.2 and~6.3. A simpler form of the argument gives the upper bound $1.5524\ldots$ (Section~6.2).

\emph{The idea.} If $a<a'$ and $b<b'$ are two different pairs of members, then $|a'/a-b'/b|=|a'b-b'a|/(ab)\ge1/(ab)$. So the ratios $a'/a$ behave like fractions with denominator $a$: the circles of radius $1/(2a^2)$ that touch the line at the points $a'/a$ do not overlap, as for Farey fractions. This limits the number of ratios close to $1$, weighted according to their denominators, and the averaging argument that Erdős and Turán \cite{ET} used for Sidon sets turns this into a bound for the number of members. For the lower bound we place a set of reals with separated sums on a logarithmic scale. Sets of reals whose sums of two are at least $1$ apart are the rulers of \cite{CR,No}. For complex numbers (Section~6) the same two ideas work in the plane: the Sidon sets of Erdős and Turán \cite{ET}, sheared so that the differences of the pair sums form a triangular lattice, and a weighted averaging over the logarithms and the arguments of the numbers.

Products of real numbers that are only required to be distinct lead to other questions; see Pach and Zakharov \cite{PZ} for sets whose sums of pairs and products of pairs are both distinct.

\section{The lower bound}

\begin{proposition}\label{prop:lower}
Let $r_1,\dots,r_n$ be real numbers in $[0,G]$, $G>0$, whose sums $r_i+r_j$ $(i\le j)$ are pairwise at least $1$ apart. If $x\ge\sqrt e$ and $G\le x^2/(2e)$, then $F(x)\ge n$.
\end{proposition}

\begin{proof}
Put $v_j=\log x-1/2+r_j/(2G)$ and $a_j=\exp(v_j)$. Then $1\le xe^{-1/2}\le a_j\le x$. Two different pairs of indices give sums $s>t$ of two of the numbers $v_j$ with $s-t\ge1/(2G)$, and $t\ge2\log x-1$. Hence $e^s-e^t\ge e^t(s-t)\ge(x^2/e)/(2G)\ge1$. In particular the $a_j$ are different.
\end{proof}

With an interval of logarithmic length $L$ in place of $1/2$ the same argument needs $G\le Le^{-2L}x^2$, and $L=1/2$ is the best choice. Using $e^s-e^t=e^t(e^{s-t}-1)$ directly, the exact sufficient condition is $xe^{-L}\ge1$ and $G\le L/\log(1+e^{2L}/x^2)$, which is slightly better for finite $x$.

\begin{proof}[Proof of the lower bound in Theorem~1.1]
For every prime $p$ Singer’s theorem \cite{Si} gives $p+1$ integers in $[0,p^2+p]$ whose differences of two different ones are distinct modulo $p^2+p+1$. Their sums of two, squares included, are distinct: if $a+b=c+d$, then $a-c=d-b$, so $a=c$ and $b=d$, or $a=d$ and $b=c$. As integers, the sums are at least $1$ apart. Let $p$ be the largest prime with $p^2+p\le x^2/(2e)$. By the prime number theorem $p\sim x/\sqrt{2e}$, and $F(x)\ge p+1$ by Proposition~2.1.
\end{proof}

\section{The upper bound for \texorpdfstring{$F$}{F}}

\subsection{The weight}

Put $y(k)=ke^{1-k}$ for $0<k\le1$. Since $y'(k)=(1-k)e^{1-k}$, the function $y$ increases from $0$ to $1$. Define $\varphi(y(k))=1/(ek)$. Then $\varphi$ is positive and decreasing on $(0,1]$, and $\varphi(y)\le1/y$ because $e^{1-k}\le e$.

\begin{lemma}\label{lem:phi}
$\varphi(y)+\varphi(z)\le1/(yz)$ for $0<y,z\le1$.
\end{lemma}

\begin{proof}
Let $y=y(k)$ and $z=y(l)$. The inequality says $(k+l)/(ekl)\le e^{k+l-2}/(kl)$, that is, $k+l\le e^{k+l-1}$. This holds because $s\le e^{s-1}$ for every real $s$.
\end{proof}

\subsection{The ratios}

Fix $0<\kappa<1$, let $A\subset[1,x]$ be admissible, and let $B$ be the set of members of $A$ that are at least $\kappa x$. Put $n=|B|$.

\begin{lemma}\label{lem:ratios}
If $a<a'$ and $b<b'$ are different pairs of members of $B$, then $|a'/a-b'/b|\ge1/(ab)$.
\end{lemma}

\begin{proof}
$|a'/a-b'/b|=|a'b-b'a|/(ab)$, and $\{a',b\}\ne\{b',a\}$: $a'=a$ is excluded, and $a'=b'$ together with $b=a$ would make the pairs equal.
\end{proof}

For $\tau>0$ let $S(\tau)$ be the sum of $2\varphi(a/x)$ over all pairs $a<a'$ of members of $B$ with $\log(a'/a)\le\tau$.

\begin{lemma}\label{lem:S}
$S(\tau)\le(e^\tau-1)x^2+2\varphi(\kappa)$.
\end{lemma}

\begin{proof}
Let $\theta_1<\dots<\theta_m$ be the ratios $a'/a$ of these pairs, with denominators $xy_1,\dots,xy_m$. They are distinct by Lemma~3.2. If $m=0$ there is nothing to prove. By Lemmas~3.2 and~3.1, $x^2(\theta_{i+1}-\theta_i)\ge1/(y_iy_{i+1})\ge\varphi(y_i)+\varphi(y_{i+1})$. We add these inequalities for $i<m$. All $\theta_i$ lie in $(1,e^\tau]$, so the left side is at most $(e^\tau-1)x^2$. The right side is $S(\tau)-\varphi(y_1)-\varphi(y_m)\ge S(\tau)-2\varphi(\kappa)$, because $y_i\ge\kappa$ and $\varphi$ is decreasing.
\end{proof}

\subsection{Averaging}

Divide $[\log\kappa,0]$ into finitely many intervals of equal length $h$ and let $0<\eps<h$. Let $n_r$ be the number of $a\in B$ with $\log(a/x)$ in the $r$-th interval (half-open, the first one closed), and let $\log Y_r$ be its upper end. Let $N_r(t)$ be the number of these points in the window $[t,t+\eps]$. Then $N_r(t)=0$ outside a range of $t$ of length $h+\eps$, $\int N_r(t)\,dt=\eps n_r$, and a pair $a<a'$ of these points lies in the window for a set of $t$ of length $(\eps-\log(a'/a))_+$, where $u_+=\max(u,0)$. By the Cauchy--Schwarz inequality
\begin{equation}\label{eq:31}
\sum(\eps-\log(a'/a))_+=\int N_r(t)(N_r(t)-1)/2\,dt\ge\tfrac12\bigl(\eps^2n_r^2/(h+\eps)-\eps n_r\bigr),
\end{equation}
where the sum is over the pairs in the $r$-th interval. For these pairs $\varphi(a/x)\ge\varphi(Y_r)$. On the other hand, summing over all pairs of members of $B$ and using Lemma~3.3,
\begin{equation}\label{eq:32}
\sum2\varphi(a/x)(\eps-\log(a'/a))_+=\int_0^\eps S(\tau)\,d\tau\le(e^\eps-1-\eps)x^2+2\eps\varphi(\kappa).
\end{equation}
Multiply \eqref{eq:31} by $2\varphi(Y_r)$, add over $r$, compare with \eqref{eq:32}, and multiply by $2/(\eps^2x^2)$. The terms with $\eps n_r$ add up to at most $2\varphi(\kappa)n/(\eps x^2)$. Since $n\le\sqrt2\,x$, for fixed $\kappa$, $h$, $\eps$ and $x\to\infty$,
\begin{equation}\label{eq:33}
\sum_r2\varphi(Y_r)\,(n_r/x)^2/(h+\eps)\le2(e^\eps-1-\eps)/\eps^2+o(1),
\end{equation}
uniformly over $A$. By the Cauchy--Schwarz inequality
\begin{equation}\label{eq:34}
(n/x)^2=\Bigl(\sum_rn_r/x\Bigr)^2\le\bigl(2(e^\eps-1-\eps)/\eps^2+o(1)\bigr)\sum_r(h+\eps)/(2\varphi(Y_r)).
\end{equation}

\subsection{The limits}

Let $x\to\infty$, then $\eps\to0$, where $2(e^\eps-1-\eps)/\eps^2\to1$, and then $h\to0$. With $u=\log y$ the sum in \eqref{eq:34} tends to
\[
\int_\kappa^1dy/(2y\varphi(y))\le\int_0^1\tfrac12e^k(1-k)e^{1-k}\,dk=(e/2)\int_0^1(1-k)\,dk=e/4,
\]
because $y\varphi(y)=e^{-k}$ and $dy=(1-k)e^{1-k}\,dk$ at $y=y(k)$. So $n\le(\sqrt e/2+o(1))x$. The members of $A$ below $\kappa x$ form an admissible set in $[1,\kappa x]$ (they do not occur if $\kappa x<1$), so there are at most $\sqrt2\,\kappa x$ of them. Hence $\limsup F(x)/x\le\sqrt e/2+\sqrt2\,\kappa$ for every $\kappa$, and $\kappa\to0$ gives $\limsup F(x)/x\le\sqrt e/2$.

\section{Four distinct numbers}

Let now $A\subset[1,x]$ be a finite set with $|ab-cd|\ge1$ for all four distinct members, and let $B$ be the set of its members that are at least $\kappa x$.

\begin{lemma}\label{lem:remove}
By removing at most $4/\kappa^2+2$ numbers from $B$ we can make all differences at least $2/(\kappa x)$.
\end{lemma}

\begin{proof}
Let $p<q$ and $s<t$ be members of $B$, all four distinct, with differences less than $2/(\kappa x)$. Then $|pt-qs|\ge1$, and division by $ps\le x^2$ gives $|(t-s)/s-(q-p)/p|\ge1/x^2$. The numbers $(q-p)/p$ are positive and less than $2/(\kappa^2x^2)$. So there are at most $2/\kappa^2+1$ pairwise disjoint pairs of this kind. Remove the members of a maximal family of them, at most $4/\kappa^2+2$ numbers. By maximality, any two remaining numbers differ by at least $2/(\kappa x)$.
\end{proof}

From now on $B$ denotes the remaining set, and $n=|B|$. We call $(a,m,b')$ with $a<m<b'$ in $B$ a \emph{bad chain} if $|m^2-ab'|<1$.

\begin{lemma}\label{lem:chains}
For each $m$ there are at most two bad chains $(a,m,b')$.
\end{lemma}

\begin{proof}
Let $(a,m,b')$ and $(c,m,d')$ be different bad chains. Then $|ab'-cd'|<2$. If $a=c$, then $|ab'-cd'|=a|b'-d'|\ge\kappa x\cdot2/(\kappa x)=2$, a contradiction, and similarly if $b'=d'$. So $a,b',c,d'$ are distinct and $|ab'-cd'|\ge1$. The products of the outer members of the bad chains at $m$ lie in the open interval $(m^2-1,m^2+1)$ and are pairwise at least $1$ apart. Hence there are at most two.
\end{proof}

Two chains can occur: the set $\{5,7.5,10,13.4,19.9\}$ satisfies the condition, and $m=10$ has the bad chains with products $5\cdot19.9=99.5$ and $7.5\cdot13.4=100.5$.

\begin{lemma}\label{lem:delete}
Delete the pair $(a,m)$ for every bad chain $(a,m,b')$. If $a<a'$ and $b<b'$ are different remaining pairs, then $|a'/a-b'/b|\ge1/(ab)$. At most $2n$ pairs are deleted.
\end{lemma}

\begin{proof}
If the four numbers are distinct, $|a'b-b'a|\ge1$. If $a=b$, then $|a'b-b'a|=a|a'-b'|\ge2$, and similarly if $a'=b'$. If $a'=b=m$, then $|a'b-b'a|=|m^2-ab'|\ge1$, since otherwise $(a,m)$ would have been deleted. The case $b'=a$ is the same.
\end{proof}

Let $S(\tau)$ be as in Section~3, over all pairs. The proof of Lemma~3.3 applies to the remaining pairs, and each deleted pair contributes at most $2\varphi(\kappa)$. So $S(\tau)\le(e^\tau-1)x^2+(4n+2)\varphi(\kappa)$. In place of \eqref{eq:33} we obtain
\[
\sum_r2\varphi(Y_r)\,(n_r/x)^2/(h+\eps)\le2(e^\eps-1-\eps)/\eps^2+(10n+4)\varphi(\kappa)/(\eps x^2).
\]

\begin{lemma}\label{lem:F4}
$F_4(x)\le\sqrt6\,x+20\log_2(2x)$ for $x\ge1$.
\end{lemma}

\begin{proof}
Let $X\ge1$ and consider the members of $A$ in $[X/2,X]$. With $\kappa=1/2$, Lemma~4.1 (with $X$ in place of $x$) removes at most $18$ of them, and then any two of the remaining $n$ differ by at least $4/X$. Their $n(n-1)/2$ products $ab$ with $a\ne b$ lie in $[X^2/4,X^2]$ and are at least $1$ apart: for four distinct numbers by assumption, and $|ab-ac|=a|b-c|\ge(X/2)(4/X)=2$. So $n(n-1)/2\le3X^2/4+1$, which gives $n\le\sqrt{3/2}\,X+2$. Hence $A$ has at most $\sqrt{3/2}\,X+20$ members in $[X/2,X]$. Add this for $X=x,x/2,x/4,\dots$ as long as $X\ge1$; there are at most $\log_2(2x)$ such $X$.
\end{proof}

\begin{proof}[End of the proof of the bound $\sqrt e/2$]
By Lemma~4.4, $n=O(x)$, so the last term of the displayed inequality tends to $0$ as $x\to\infty$ for fixed $\kappa$, $h$, $\eps$, and \eqref{eq:34} follows as before. The numbers removed in Lemma~4.1 are bounded in number for fixed $\kappa$, and by Lemma~4.4 (with $\kappa x$ for $x$) at most $\sqrt6\,\kappa x+20\log_2(2\kappa x)$ members of $A$ are below $\kappa x$. So $\limsup F_4(x)/x\le\sqrt e/2+\sqrt6\,\kappa$ for every $\kappa$.
\end{proof}

\section{Remarks}

\paragraph{The weight.} The function $\varphi(y)=1/y-1/2$ also satisfies Lemma~3.1, because $1/(yz)-1/y-1/z+1=(1/y-1)(1/z-1)\ge0$. It gives the bound $\sqrt{\log2}=0.8325\ldots$. The weight used above is the best one in the following sense. Consider densities $\rho\ge0$ on $(0,1]$ and a pairing $y\leftrightarrow z$ of $(0,1]$ with itself that preserves the measure $\rho(y)^2y\,dy$, with $\int\rho(y)^2y\cdot dy/(yz)\le1$. By Lemma~3.1 and the Cauchy--Schwarz inequality $(\int\rho\,dy)^2\le e/4$. For $\rho$ proportional to $e^k$ and the pairing $k\leftrightarrow1-k$ every inequality is an equality. So the comparison of neighbouring ratios alone gives nothing better than $\sqrt e/2$. Comparing three consecutive ratios gives a little more (Proposition~5.5).

\paragraph{The limit of the method.} Can a weight better than $2\varphi$ be found by comparing more than two ratios at a time? The following proposition shows that the argument of Section~3 cannot give a bound below $0.7968$ in this way.

\begin{proposition}[computer-assisted]\label{prop:limit}
Let $\psi$ be a positive measurable function on $(0,1]$. Suppose that for every $\kappa>0$ there is a number $K$ such that $\sum\psi(y_i)\le T+K$ for all finite families of real numbers $s_i$, in an interval of length $T$, and $y_i\in[\kappa,1]$ with $|s_i-s_j|\ge1/(y_iy_j)$ for all $i\ne j$. Then $\int_0^1dy/(y\psi(y))>0.7968^2$.
\end{proposition}

Lemma~3.3 is the case $\psi=2\varphi$, with $s_i=x^2\theta_i$, where the integral is $e/4$. In general, equally spaced $s_i$ with all $y_i$ equal to $y$ give $\psi(y)\le1/y^2$. So $\Psi(y)=\sup\{\psi(z):y\le z\le1\}$ is finite, and it is nonincreasing. It satisfies the hypothesis with the same $K$, because the numbers $y_i$ may be increased without violating the inequalities, and each supremum can be approximated. Hence the argument of Section~3 applies with $\Psi$ in place of $2\varphi$: the functions $1/\Psi(e^u)$ are bounded and monotone on $[\log\kappa,0]$, so the sums in \eqref{eq:34} converge. It gives the bound $(\int_0^1dy/(y\Psi(y)))^{1/2}\le(\int_0^1dy/(y\psi(y)))^{1/2}$ in place of $\sqrt e/2$. Since $\Psi$ satisfies the hypothesis of Proposition~5.1, this bound is never below $0.7968$.

\begin{proof}
We use a periodic packing found by computer. It consists of numbers $1/20=e_0<e_1<\dots<e_M=1$, $M=100$, and a family $(s_i,y_i)$, $i\in\mathbb Z$, with $|s_i-s_j|\ge1/(y_iy_j)$ for all $i\ne j$, which is invariant under the translation by $L$. Every $y_i$ is one of $e_0,\dots,e_{M-1}$, and in each period the value $e_b$ occurs $c_b$ times, 1144 circles in all. Put $w_b=\log(e_{b+1}/e_b)$ and $C=\sum_b(c_bw_b/L)^{1/2}$. For the packing $C>0.7968$; see Section~7.

Let $0\le u<1$ and replace each $y_i=e_b$ by $e_b^{1-u}e_{b+1}^u$. The numbers $y_i$ become larger but stay at most $1$, so the inequalities remain true. Apply the hypothesis with $\kappa=1/20$ to $N$ consecutive periods and let $N\to\infty$. This gives $\sum_bc_b\psi(e_b^{1-u}e_{b+1}^u)\le L$. Integrate over $u$ and put $P_b=\int\psi(y)\,dy/y$ and $Q_b=\int dy/(y\psi(y))$, both over $[e_b,e_{b+1}]$. Every $c_b$ is positive. Then $\sum_bc_bP_b/w_b\le L$, and $P_bQ_b\ge w_b^2$ by the Cauchy--Schwarz inequality. Hence
\[
C^2=\Bigl(\sum_b(c_bw_b/L)^{1/2}\Bigr)^2\le\sum_bc_bw_b/(LQ_b)\cdot\sum_bQ_b\le\sum_bc_bP_b/(Lw_b)\cdot\sum_bQ_b\le\int_0^1dy/(y\psi(y)).
\]
Here all $P_b$ are finite, because $c_b>0$. If the last integral is infinite there is nothing to prove, and otherwise all $Q_b$ are finite and positive.
\end{proof}

The constant can be raised by rescaling. If $\psi$ satisfies the hypothesis of Proposition~5.1 and $0<s\le1$, so does $\psi_s(y)=s^2\psi(sy)$: replace each $y_i$ by $sy_i$ and each $s_i$ by $s_i/s^2$, apply the hypothesis and multiply by $s^2$. The proof applied to $\psi_s$ gives $\int dy/(y\psi(y))\ge s^2C^2$ over $[s/20,s]$. Adding this for $s=1,1/20,1/20^2,\dots$ gives $\int_0^1dy/(y\psi(y))\ge C^2/(1-1/400)$, so $0.7968$ in Proposition~5.1 may be replaced by $0.7978$.

A simpler example is given by the Farey fractions. Let $\eta>0$ be fixed and consider the reduced fractions in $(1,1+\eta]$ with denominators at most $x$. They satisfy the inequalities of Lemma~3.2, and as $x\to\infty$ the numbers $y=(\text{denominator})/x$ have density $(6/\pi^2)\,y\,dy$ per unit of the scaled length $\eta x^2$. This gives only $\sqrt6/\pi=0.7796\ldots$ in place of $0.7968$. Neither configuration need come from the ratios of a single admissible set, so a proof that uses more than the spacing of the ratios is not excluded.

The packings that we found for $y\ge1/q$, $q\le14$, reach 98 to 99 percent of what Lemma~3.1 alone permits in the same range, and for larger $q$ the search was less thorough. Lemma~5.4 below gives a weight of this kind with the bound $0.82386$ (Proposition~5.5), so $\sqrt e/2$ can be lowered by this method, although only slightly.

\paragraph{Using the products.} The method of Section~3 uses only the spacing of the ratios. The spacing of the products themselves lowers the bound a little.

\begin{proposition}\label{prop:products}
$\limsup F_4(x)/x<0.82407$.
\end{proposition}

\begin{proof}
Let $A_x\subset[1,x]$ be sets as in Section~4 with $|A_x|/x\to m$ along a sequence $x\to\infty$, and let $\mu_x$ be the measure on $[0,1]$ with mass $1/x$ at each point $a/x$, $a\in A_x$. By Lemma~4.4 we may pass to a subsequence on which $\mu_x$ converges weakly to a measure $\mu$ of total mass $m$, and $\mu$ has no atom at $0$ (apply Lemma~4.4 on $[1,\kappa x]$ and let $\kappa\to0$). Put $w(y)=2y\varphi(y)$, so that $w(y)=2e^{-k}$ at $y=y(k)$, and write $\|g\|^2=\int_0^1wg^2\,dy$.

\emph{(i) A density.} Take partitions of $[\log\kappa,0]$ into intervals of equal length $h$ whose end points carry no mass of $\mu$ in the variable $\log y$. In \eqref{eq:33} and in its form in Section~4, $n_r/x$ tends to the $\mu$-mass of the $r$-th interval as $x\to\infty$, and then $\eps\to0$ gives $\sum_r2\varphi(Y_r)\mu_r^2/h\le1$. So the step functions $\mu_r/h$ in the variable $u=\log y$ have weighted squared norms at most $1$, with the weight $2\varphi(e^u)$ up to a factor $1+o(1)$ as $h\to0$, since $\varphi$ is continuous and positive on $[\kappa,1]$. By weak compactness in $L^2$ and lower semicontinuity of the norm, $\mu$ has a density $g(u)$ with $\int2\varphi(e^u)g(u)^2\,du\le1$ on $[\log\kappa,0]$. Write $d\mu=f(y)\,dy$, so that $g(\log y)=yf(y)$, and let $\kappa\to0$:
\begin{equation}\label{eq:51}
\|f\|^2=\int_0^1w(y)f(y)^2\,dy\le1.
\end{equation}

\emph{(ii) Products.} For $0<t<1$,
\begin{equation}\label{eq:52}
P_f(t)=\int_t^1f(y)f(t/y)\,dy/y\le2.
\end{equation}
Let $I$ be an open interval in $[t_0,1]$ with $t_0>0$, and take $\kappa<t_0$. If $ab\in x^2I$ with $a,b\in A_x$, then $a,b\ge t_0x$. After Lemma~4.1 removes $O_\kappa(1)$ members, the products $ab$ with $a\ne b$ of the remaining members above $\kappa x$ are at least $1$ apart: for four distinct numbers by assumption, and $|ab-ac|\ge\kappa x\cdot2/(\kappa x)=2$. So at most $x^2|I|+1$ of them lie in $x^2I$. The removed members and the squares give $O_\kappa(x)$ more ordered pairs, by Lemma~4.4. So the ordered pairs $(a,b)$ with $ab\in x^2I$ number at most $2x^2|I|+O_\kappa(x)$. Divide by $x^2$ and let $x\to\infty$: the image of $\mu\times\mu$ under $(y,z)\mapsto yz$ gives mass at most $2|I|$ to every open interval $I\subset(0,1)$. Its density is $P_f$, so \eqref{eq:52} holds almost everywhere. In the variable $s=-\log y$, $P_f$ is a convolution of the function $e^{-s/2}f(e^{-s})$, which is square integrable by \eqref{eq:51}, with itself, so $P_f$ is continuous on $(0,1)$ and \eqref{eq:52} holds everywhere.

\emph{(iii) Comparison with the extremal density.} Put $M=\sqrt e/2$ and $\fs(y)=1/(Mw(y))=e^k/\sqrt e$ at $y=y(k)$. Then $\|\fs\|=1$ and $\int\fs\,dy=M$: this is the case of equality in Section~3. The inner product of $f$ and $\fs$ is $m/M$, so by \eqref{eq:51} $\|f-\fs\|^2\le2-2m/M$, that is,
\begin{equation}\label{eq:53}
m\le M\bigl(1-\tfrac12\|f-\fs\|^2\bigr).
\end{equation}
Let $q=(\fs-f)_+$. Since $f\ge\fs-q\ge0$, $f(y)f(t/y)\ge\fs(y)\fs(t/y)-q(y)\fs(t/y)-\fs(y)q(t/y)$. Integrate against $dy/y$ over $[t,1]$, use the symmetry $y\leftrightarrow t/y$ and the Cauchy--Schwarz inequality:
\begin{equation}\label{eq:54}
P_{\fs}(t)-P_f(t)\le2\int_t^1q(y)\fs(t/y)\,dy/y\le2\|f-\fs\|\,B_t,\qquad B_t^2=\int_t^1\fs(t/y)^2/(w(y)y^2)\,dy.
\end{equation}

\emph{(iv) Estimates.} Since $(e^{k(y)}-1)(e^{k(t/y)}-1)\ge0$, $P_{\fs}(t)\ge e^{-1}\bigl(\log(1/t)+2\int_t^1(e^{k(y)}-1)\,dy/y\bigr)$. With $dy/y=(1-k)\,dk/k$, the integral over $(0,1]$ is $\sum_{j\ge1}1/(j!\,j(j+1))\ge1/2+1/12+1/72$, and the part with $y<t$ is at most $(e-1)t$, because $e^k-1\le(e-1)k$ and $k(y)\le y$. Hence $P_{\fs}(t)\ge Q(t)=e^{-1}(\log(1/t)+43/36-2(e-1)t)$. Next, with $z=t/y$, $tB_t^2=\int_t^1\fs(z)^2/w(t/z)\,dz$. By convexity $1/w(y)=e^k/2\le(1+(e-1)y)/2$ and $\fs(z)^2=e^{2k-1}\le e^{-1}+(e-e^{-1})z$, and $\int_0^1\fs^2\,dz=e-2$. Hence
\[
tB_t^2\le D(t)=(e-2)/2+((e-1)t/2)\bigl(e^{-1}\log(1/t)+(e-e^{-1})(1-t)\bigr).
\]
If $Q(t)>2$, then \eqref{eq:52} and \eqref{eq:54} give $\|f-\fs\|\ge(Q(t)-2)/(2B_t)$, and \eqref{eq:53} gives $m\le M\bigl(1-t(Q(t)-2)^2/(8D(t))\bigr)$. At $t=1/500$, $Q(t)=2.7231\ldots$, $D(t)=0.3670\ldots$ and the right side is $0.824067\ldots<0.82407$.
\end{proof}

The gain is small: $\sqrt e/2=0.824360\ldots$. With the exact values of $P_{\fs}(t)$ and $B_t$ in place of $Q(t)$ and $D(t)$ the same argument gives $0.82406$.

\paragraph{Three consecutive ratios.} Lemma~3.3 compares neighbouring ratios only. Comparing three consecutive ratios gives a slightly larger weight. Write $y=y(k)$ as in Section~3.1, so that $\varphi(y(k))=1/(ek)$, and put
\[
c=2/5,\qquad h(k)=c(1-5k)_+^2,\qquad \psi(y(k))=(2/k+h(k))/e=2\varphi(y(k))+h(k)/e.
\]
Then $\psi$ is positive and decreasing, and $\psi=2\varphi$ for $y\ge y(1/5)$. For $0<k,l\le1$ put $D(k,l)=(e^{k+l-1}-k-l)/(kl)$. Then $D(k,l)\ge0$, because $s\le e^{s-1}$; this is Lemma~3.1.

\begin{lemma}[computer-assisted]\label{lem:three}
For all $k,l,r\in(0,1]$,
\begin{equation}\label{eq:55}
\max\{D(k,l)+D(l,r),\,D(k,r)-2/l\}\ge h(k)+h(r).
\end{equation}
\end{lemma}

\begin{proof}
Both sides are symmetric in $k$ and $r$, and the right side is $0$ if $k,r\ge1/5$. Divide $(0,1]$ into the intervals $I_i=(i/N,(i+1)/N]$, $0\le i<N$, with $N=250$. Let $k\in I_i$ and $l\in I_j$, and put $u=k+l-1$. Since $e^u-1-u$ decreases for $u<0$ and increases for $u>0$, $D(k,l)$ is at least the value of $e^u-1-u$ at the point of the range of $u$ nearest to $0$, times $N^2/((i+1)(j+1))$; this value is bounded below by a rational number. Further $2/l<2N/j$ for $j\ge1$, and $h(k)\le c(1-5i/N)_+^2$. This reduces \eqref{eq:55} to one inequality between rational numbers for each triple $(i,j,m)$ with $i\le m$ and $i<50$, 2,818,750 in all (for $j=0$ only the first term of the maximum is used). All of them hold, with a least margin above $0.002$; see Section~7.
\end{proof}

\begin{lemma}\label{lem:psi}
Let $0<\kappa<1$, and let $s_1<\dots<s_m$ and $y_1,\dots,y_m\in[\kappa,1]$ satisfy $|s_i-s_j|\ge1/(y_iy_j)$ for all $i\ne j$. Then $\sum_i\psi(y_i)\le s_m-s_1+2\varphi(\kappa)+2c/e$.
\end{lemma}

\begin{proof}
Write $y_i=y(k_i)$ and $E_i=e(s_{i+1}-s_i)-1/k_i-1/k_{i+1}$ for $i<m$. Since $e/(y(k)y(l))=e^{k+l-1}/(kl)$, the hypothesis for the pair $(i,i+1)$ gives $E_i\ge D(k_i,k_{i+1})\ge0$, and the hypothesis for the pair $(i,i+2)$ gives $E_i+E_{i+1}\ge D(k_i,k_{i+2})-2/k_{i+1}$. By Lemma~5.3, $E_i+E_{i+1}\ge h(k_i)+h(k_{i+2})$ for $i\le m-2$. Add this for $i=1,\dots,m-2$. Each $E_i$ occurs at most twice, and each $h(k_i)$ occurs twice except $h(k_1)$, $h(k_2)$, $h(k_{m-1})$ and $h(k_m)$, which occur once. Since $0\le h\le c$, this gives $\sum_{i<m}E_i\ge\sum_ih(k_i)-2c$. For $m\le3$ the same bound follows from $E_i\ge0$ and, for $m=3$, from the inequality for $i=1$. On the other hand $\sum_{i<m}E_i=e(s_m-s_1)-\sum_i2/k_i+1/k_1+1/k_m$, and $1/(ek_i)=\varphi(y_i)\le\varphi(\kappa)$. Divide by $e$.
\end{proof}

\begin{proposition}\label{prop:three}
$\limsup F_4(x)/x\le\bigl(\int_0^1dy/(y\psi(y))\bigr)^{1/2}<0.82386$.
\end{proposition}

\begin{proof}
By Lemma~5.4, $\psi$ satisfies the hypothesis of Proposition~5.1 with $K=2\varphi(\kappa)+2c/e$, and it is nonincreasing. So, as explained after Proposition~5.1, the argument of Section~3 applies with $\psi$ in place of $2\varphi$. In Section~4, Lemma~5.4 applies to the ratios of the remaining pairs of Lemma~4.3, and the at most $2n$ deleted pairs add at most $2n\psi(\kappa)$, which disappears in the limit as before. With $dy/y=(1-k)\,dk/k$ and $d(k)=kh(k)/2$,
\[
\int_0^1dy/(y\psi(y))=(e/4)\int_0^12(1-k)/(1+d(k))\,dk.
\]
The maximum of $d$ is $\delta=4/675$, at $k=1/15$, so $2(1-k)/(1+d)\le2(1-k)-2(1-k)d/(1+\delta)$ and the integral is at most $(e/4)(1-cJ/(1+\delta))$, where $J=\int_0^{1/5}k(1-k)(1-5k)^2\,dk=23/7500$. This gives $(\sqrt e/2)(1-cJ/(1+\delta))^{1/2}=0.8238578\ldots<0.82386$ (the integral itself gives $0.8238572\ldots$).
\end{proof}

Proposition~5.5 uses only the spacing of the ratios, so by Proposition~5.1 and the rescaling remark after it no weight of this kind gives less than $0.7978$.

\begin{proposition}\label{prop:combined}
$\limsup F_4(x)/x<0.82359$.
\end{proposition}

\begin{proof}
Follow the proof of Proposition~5.2 with $\psi$ in place of $2\varphi$. Step (i), with Lemma~5.4 in place of Lemma~3.3, gives a density $f$ with $\|f\|_W^2=\int_0^1Wf^2\,dy\le1$, where $W(y)=y\psi(y)=w(y)(1+d(k))$ at $y=y(k)$. Step (ii) is unchanged, so \eqref{eq:52} holds. Put $g=1/(MW)=\fs/(1+d)$. Then the inner product of $f$ and $g$ for $W$ is $m/M$, and since $w\fs^2\,dy=2(1-k)\,dk$, $1-\|g\|_W^2=\int_0^12(1-k)d(k)/(1+d(k))\,dk\ge cJ/(1+\delta)$, with $J$ and $\delta$ as in Proposition~5.5. Hence
\begin{equation}\label{eq:56}
2m/M=\|f\|_W^2+\|g\|_W^2-\|f-g\|_W^2\le2-cJ/(1+\delta)-\|f-g\|_W^2.
\end{equation}
Since $\fs/(1+\delta)\le g\le\fs$, \eqref{eq:52} gives $P_g(t)-P_f(t)\ge P_{\fs}(t)/(1+\delta)^2-2$. As in \eqref{eq:54}, with $q=(g-f)_+$ and since $W\ge w$ and $g\le\fs$, $P_g(t)-P_f(t)\le2\|f-g\|_WB_t$. At $t=1/500$, Proposition~5.2 (iv) gives $P_{\fs}(t)\ge Q(t)>2.7231$ and $tB_t^2\le D(t)<0.3671$. So $R=2.7231/(1+\delta)^2-2>0$ and $\|f-g\|_W^2\ge tR^2/(4\cdot0.3671)$. Put this into \eqref{eq:56}:
\[
m\le M\bigl(1-cJ/(2(1+\delta))-R^2/(8\cdot500\cdot0.3671)\bigr)=0.8235899\ldots<0.82359.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~1.1]
The lower bound is proved in Section~2. The upper bound for $F_4$ is Proposition~5.6, and it holds for $F$ because $F(x)\le F_4(x)$.
\end{proof}

\paragraph{The lower bound.} In Proposition~2.1 the spacing is exactly right only at the lower end of the interval. Products near $x^2$ are about $e$ times farther apart than required.

\section{Complex numbers}

In this section $h_1,\dots,h_k$ are complex numbers with $|h_i|\le n$ and $|h_ah_b-h_ch_d|\ge1$ whenever $\{a,b\}\ne\{c,d\}$, squares included, and $G(n)$ is the largest such $k$.

\subsection{The construction}

\begin{proposition}\label{prop:construction}
Let $p$ be an odd prime and put $L=\pi\sqrt3/21$, $\alpha=3/14$ and $\lambda=2\pi/\sqrt{21}$. If $2n^2e^{-2L}\sin(\lambda/(2p))\ge1$, then $G(n)\ge p$.
\end{proposition}

\begin{proof}
For $x=0,1,\dots,p-1$ let $r_x\in\{0,\dots,p-1\}$ be the residue of $x^2$ modulo $p$, and put $h_x=n\exp(-L+Lx/p+2\pi i(r_x+\alpha x)/p)$. Then $ne^{-L}\le|h_x|<n$.

Different pairs $a\le b$ and $c\le d$ give different pairs $(S,R)$, where $S=a+b$ and $R\equiv a^2+b^2\pmod p$. Indeed $2ab\equiv S^2-R$, so $a$ and $b$ are the roots of $z^2-Sz+ab$ over $\mathbb Z/p\mathbb Z$, and they are determined by their residues. This is the construction of Erdős and Turán \cite{ET}.

Now let $\{a,b\}\ne\{c,d\}$, labelled so that $m=(a+b)-(c+d)\ge0$, and let $z=\log(h_ah_b)-\log(h_ch_d)$, with the imaginary part taken in $(-\pi,\pi]$. Then $z=u+iv$ with $pu=Lm$ and $pv=2\pi(j+\alpha m)$ for an integer $j\equiv(r_a+r_b)-(r_c+r_d)\pmod p$. If $m=0$, then $j\ne0$ by the previous step. One computes
\[
p^2(u^2+v^2)/\lambda^2=m^2+9mj+21j^2=(m+4j)^2+(m+4j)j+j^2,
\]
which is a positive integer, because $X^2+XY+Y^2$ takes only positive integer values at the nonzero integer points. So $u^2+v^2\ge d^2$, where $d=\lambda/p$.

Since $u\ge0$, $|e^z-1|^2=(e^u-1)^2+4e^u\sin^2(v/2)\ge u^2+4\sin^2(v/2)$. If $|v|\ge d$, then $4\sin^2(v/2)\ge4\sin^2(d/2)$, because $|v|\le\pi$. If $|v|<d$, then $2|\sin(v/2)|\ge|v|\cdot2\sin(d/2)/d$ by the concavity of the sine on $[0,\pi/2]$, and since $2\sin(d/2)\le d$, $u^2+4\sin^2(v/2)\ge(u^2+v^2)(2\sin(d/2)/d)^2\ge4\sin^2(d/2)$. In both cases
\[
|h_ah_b-h_ch_d|=|h_ch_d|\cdot|e^z-1|\ge2n^2e^{-2L}\sin(\lambda/(2p))\ge1.
\]
In particular the numbers $h_x$ are different.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~1.2]
Let $\eps>0$. Since $2\sin(\lambda/(2p))\sim\lambda/p$, once $n$ is large the condition of Proposition~6.1 holds for every prime $p$ in $[(1-2\eps)\lambda e^{-2L}n^2,(1-\eps)\lambda e^{-2L}n^2]$, and by the prime number theorem this interval contains a prime. Hence $\liminf G(n)/n^2\ge\lambda e^{-2L}=C_0$.
\end{proof}

\paragraph{Remarks.} (1) Without the shear, that is, with $\alpha=0$ and $L=1/2$, the same proof gives $G(n)\ge p$ whenever $p\le n^2/(2e)$, so $\liminf G(n)/n^2\ge1/(2e)=0.1839\ldots$. This is the analogue of Proposition~2.1, and for this construction $1/(2e)$ is best possible. For large $p$ let $K=(p-1)/2$, let $s$ be the largest integer with $s(s+2)\le K$, and put $t=K-s(s+1)$. The pairs $(t,t)$ and $(t-s,t+s+1)$ have sums $2t$ and $2t+1$, and their sums of squares differ by exactly $p$. So their products have the same argument, and they differ by $(1+O(p^{-1/2}))n^2/(2ep)$. (2) The shear $\alpha$ makes the points $p(u,v)/\lambda$ lie on a lattice whose norm is $X^2+XY+Y^2$, that is, on an equilateral triangular lattice. We do not know whether another choice of $L$, $\alpha$ or of the Sidon set gives a larger constant.

\subsection{The upper bound}

We use Oler’s inequality in the form of Folkman and Graham \cite{FG}: if $K$ is a compact convex set in the plane with area $A(K)$ and perimeter $P(K)$, then a subset of $K$ whose points are pairwise at least $\delta$ apart has at most $\kappa A(K)/\delta^2+P(K)/(2\delta)+1$ points, where $\kappa=2/\sqrt3$. Applied to the $k(k+1)/2$ products, which lie in the disk of radius $n^2$, it gives $G(n)\le(4\pi/\sqrt3)^{1/2}n^2+O(1)=2.6935\ldots n^2+O(1)$. Weighted averaging over the quotients of the numbers, as in Section~3, gives more.

Put $\beta=3/4$ and $\alpha=\beta e^{1-2\beta}=(3/4)e^{-1/2}$. The function $y(k)=ke^{\beta(1-k)}$ increases from $0$ to $1$ on $(0,1]$. Put $y_0=y(1/3)=e^{1/2}/3$ and define $\omega(y(k))=\alpha/k$ for $1/3\le k\le1$ and $\omega(y)=1/y-\alpha$ for $0<y\le y_0$. Both formulas give $3\alpha$ at $y_0$, because $1/y_0=4\alpha$. Then $\omega$ is positive and decreasing on $(0,1]$, and $\omega\ge\omega(1)=\alpha$.

\begin{lemma}\label{lem:omega}
$\omega(y)+\omega(z)\le1/(yz)$ for $0<y,z\le1$, and
\begin{equation}\label{eq:61}
\int_0^1dy/(y\omega(y)^2)=(16e/9)(\log(3/4)+29/54)=1.2050\ldots.
\end{equation}
\end{lemma}

\begin{proof}
Let $\omega_0(y(k))=\alpha/k$ for all $0<k\le1$. First, $\omega_0(y)+\omega_0(z)\le1/(yz)$: with $y=y(k)$, $z=y(l)$ and $s=k+l$ this says $\alpha s\le e^{\beta(s-2)}$. The right side is a convex function of $s$, and the line $\alpha s$ is its tangent at $s=1/\beta$, where both sides equal $e^{1-2\beta}$. So the inequality holds for all $s$. Now put $X=1/y$ and $Z=1/z$, so that $X,Z\ge1$ and $1/(yz)=XZ$, and let $x_0=1/y_0=4\alpha$.

If $y,z\ge y_0$, then $\omega=\omega_0$ at both points. If $y,z\le y_0$, the inequality says $X+Z-2\alpha\le XZ$, that is, $(X-1)(Z-1)\ge1-2\alpha$. This holds because $X,Z\ge x_0$ and $(x_0-1)^2-(1-2\alpha)=2\alpha(8\alpha-3)>0$. If $y\le y_0\le z$, the first step at the points $y_0$ and $z$ gives $\omega(z)\le x_0Z-3\alpha$, so $\omega(y)+\omega(z)\le X-\alpha+x_0Z-3\alpha\le X+x_0(Z-1)\le XZ$, because $X\ge x_0$ and $Z\ge1$ (here $x_0=4\alpha$).

For the integral over $[y_0,1]$, $dy/y=(1/k-\beta)\,dk$ and $1/\omega^2=k^2/\alpha^2$, so it equals $\alpha^{-2}\int_{1/3}^1(k-\beta k^2)\,dk=\alpha^{-2}\cdot11/54$. Over $(0,y_0]$ put $v=\alpha y$: it equals $\int y\,dy/(1-\alpha y)^2=\alpha^{-2}\int_0^{1/4}v\,dv/(1-v)^2=\alpha^{-2}(\log(3/4)+1/3)$. Finally $\alpha^{-2}=16e/9$.
\end{proof}

\begin{lemma}\label{lem:averaging}
Let $0<\kappa<1$. For every set as above, the number $m$ of its members with $|h_i|\ge\kappa n$ satisfies $m^2\le\bigl(2\int_\kappa^1dy/(y\omega(y)^2)+o(1)\bigr)n^4$ as $n\to\infty$, uniformly in the set.
\end{lemma}

\begin{proof}
Identify the cylinder $Z=\mathbb C/2\pi i\mathbb Z$ with $\mathbb R\times(\mathbb R/2\pi\mathbb Z)$, and put $b_i=\log(h_i/n)\in Z$ and $y_i=|h_i|/n$. Divide $[\log\kappa,0]$ into intervals of equal length $h$, let $n_r$ be the number of members with $\log y_i$ in the $r$-th interval, and let $\log Y_r$ be its upper end. Fix $0<\rho<1/4$, let $D$ be the disk of radius $\rho$ about $0$, of area $A=\pi\rho^2$, and let $\Phi_r$ be the sum of the indicator functions of the disks $b_i+D$ over the members in the $r$-th interval. Then $\int\Phi_r=n_rA$, and $\Phi_r$ vanishes outside a set of area $2\pi(h+2\rho)$, so by the Cauchy--Schwarz inequality
\begin{equation}\label{eq:62}
n_r^2A^2/(2\pi(h+2\rho))\le\int\Phi_r^2=n_rA+\int_DN_r(t)\,dt,
\end{equation}
where $N_r(t)$ is the number of ordered pairs $i\ne j$ in the $r$-th interval with $b_i-b_j\in D-t$. Such a difference has a unique representative $w\in\mathbb C$ with $|w|<2\rho$, and $e^w=h_i/h_j$. For different ordered pairs $(i,j)\ne(k,l)$ with $i\ne j$ and $k\ne l$,
\[
|h_i/h_j-h_k/h_l|=|h_ih_l-h_kh_j|/|h_jh_l|\ge1/(n^2y_jy_l)\ge(\omega(y_j)+\omega(y_l))/n^2,
\]
because $\{i,l\}=\{k,j\}$ would force $(i,j)=(k,l)$ or $i=j$, and by Lemma~6.2. So the open disks of radius $\omega(y_j)/n^2$ about the quotients $h_i/h_j$ are disjoint. For two such differences $w$ and $w'$ the segment between them stays in the disk $|\cdot|\le2\rho$, so $|e^w-e^{w'}|\le e^{2\rho}|w-w'|$, and the disks of radius $e^{-2\rho}\omega(y_j)/n^2$ about the corresponding differences $w$ are disjoint too. Those with $w\in D-t$ lie in a disk of radius $\rho+O(n^{-2})$, and for a pair in the $r$-th interval $\omega(y_j)\ge\omega(Y_r)$. Comparing areas, for every $t$
\[
\sum_r\omega(Y_r)^2N_r(t)\le e^{4\rho}n^4(A+O(n^{-2}))/\pi.
\]
Multiply \eqref{eq:62} by $\omega(Y_r)^2$, add over $r$ and use this bound. Since $\sum_rn_r=m=O(n^2)$, dividing by $A^2n^4$ gives $\sum_r\omega(Y_r)^2(n_r/n^2)^2\le2(h+2\rho)e^{4\rho}+o(1)$. By the Cauchy--Schwarz inequality
\[
(m/n^2)^2=\Bigl(\sum_rn_r/n^2\Bigr)^2\le(2e^{4\rho}+o(1))\sum_r(h+2\rho)/\omega(Y_r)^2.
\]
Let $n\to\infty$, then $\rho\to0$ and then $h\to0$: the sum tends to $\int_\kappa^1dy/(y\omega(y)^2)$.
\end{proof}

\begin{corollary}\label{cor:15524}
$\limsup G(n)/n^2\le\bigl(2\int_0^1dy/(y\omega(y)^2)\bigr)^{1/2}=1.5524\ldots$.
\end{corollary}

\begin{proof}
Let $0<\kappa<1$. The members with $|h_i|<\kappa n$ form a set as above with $\kappa n$ in place of $n$, so there are at most $G(\kappa n)=O(\kappa^2n^2)$ of them. By Lemmas~6.2 and~6.3 there are at most $\bigl((2\int_0^1dy/(y\omega^2))^{1/2}+o(1)\bigr)n^2$ others. Let $\kappa\to0$ and use \eqref{eq:61}.
\end{proof}

\paragraph{Remarks.} (1) Lemma~6.3 is the two-dimensional form of the averaging in Section~3: the quotients $h_i/h_j$ play the part of the ratios $a'/a$, and disks of radius $\omega(y)/n^2$ take the place of intervals of radius $\varphi(y)/x^2$. (2) The weight $\omega_0$ alone gives $(8e/9)^{1/2}=(2/3)\sqrt{2e}=1.5544\ldots$, and among the weights $\alpha/k$ with $y(k)=ke^{\beta(1-k)}$, $1/2\le\beta\le1$, the choice $\beta=3/4$ is the best; $\beta=1$ is the weight $\varphi$ of Section~3, which gives $e/\sqrt3=1.5694\ldots$. Replacing $\omega_0$ by $1/y-\alpha$ for $y\le y_0$ makes the weight larger there. We do not know the best weight. (3) Without a weight, with $\omega\equiv1/2$ on an annulus $rn<|h|\le n$, Oler’s inequality for the products of modulus at most $rn^2$ and $r=1/\sqrt2$, the argument gives $(2\pi(1+\log2)/\sqrt3)^{1/2}=2.4783\ldots$.

\subsection{Unequal disks}

The proof of Lemma~6.3 compares the total area of the disks with the area of the region that contains them. Disks cannot fill a region, and the following lemma measures how much space they leave, even when their radii are different.

Put $a=5/4$, $b=9/8$, $c_1=\pi^2/108$, $c_2=2\pi^4/(15\cdot6^4)$ and
\[
D(u)=u^2+c_1(3a^2u^{2/3}-2a^3)+c_2(5b^4u^{2/5}-4b^5),\qquad u\ge1.
\]
$D$ is positive and increasing, and $D(1)=1.0794\ldots$.

\begin{lemma}\label{lem:power}
Let a square of area $B$ contain $N>0$ disks with disjoint interiors and radii $r_i=r_0u_i$, $u_i\ge1$. Then $B\ge\pi r_0^2\sum_iD(u_i)$.
\end{lemma}

\begin{proof}
Repeat the square by translations; the disks and their translates form a periodic packing of the plane. The power cell of the disk with center $z_i$ and radius $r_i$ is the set of points $z$ for which $|z-z_i|^2-r_i^2$ is smallest. It is a convex polygon and contains its disk, because this quantity is at most $0$ in the disk and at least $0$ for every other disk. The cells form a periodic tiling. Let $s_i$ be the number of sides of the $i$-th cell. On the torus obtained from the square (taken twice as large if necessary, so that no cell meets its own translate), the tiling has $N$ faces, $E$ edges and $V$ vertices, $V-E+N=0$, $3V\le2E$ and $\sum s_i=2E$. Hence $\sum s_i\le6N$.

A convex polygon with $s$ sides that contains a disk of radius $r$ has area at least $r^2s\tan(\pi/s)$ \cite{FT}, and $\tan x\ge x+x^3/3+2x^5/15$ for $0\le x<\pi/2$. So the cell of the $i$-th disk has area at least $\pi r_i^2(1+\pi^2/(3s_i^2)+2\pi^4/(15s_i^4))$. By the inequality of arithmetic and geometric means, $u^2/s^2+2c^3s\ge3c^2u^{2/3}$ and $u^2/s^4+4c^5s\ge5c^4u^{2/5}$ for $c>0$. Apply them with $c=a/6$ and $c=b/6$, add over $i$ and use $\sum s_i/6\le N$: the sum of the cell areas is at least $\pi r_0^2\sum D(u_i)$. The cells of the $N$ disks tile the torus, whose area is $B$.
\end{proof}

For equal disks this gives $B\ge1.0794\cdot N\pi r^2$, while the hexagonal packing gives the best constant $2\sqrt3/\pi=1.1026\ldots$. The point of the lemma is that it does not require equal radii.

\begin{proof}[Proof of the upper bound in Theorem~1.2]
In the proof of Lemma~6.3 replace the disk $D$ by a square of the same diameter $2\rho$, centred at $0$; this changes nothing else. The disks about the differences $w$ have radii $e^{-2\rho}\omega(y_j)/n^2$, and $\omega\ge\alpha$, so Lemma~6.5 applies with $r_0=e^{-2\rho}\alpha/n^2$ and $u=\omega(y_j)/\alpha$. It replaces $\omega(y)^2$ by $\Omega(y)=\alpha^2D(\omega(y)/\alpha)$ in the comparison of areas. $\Omega$ is decreasing, like $\omega^2$, so the rest of the proof goes through, and as in Corollary~6.4
\begin{equation}\label{eq:63}
\limsup G(n)/n^2\le C_1=\Bigl((2/\alpha^2)\int_0^1dy/(yD(\omega(y)/\alpha))\Bigr)^{1/2}=1.4922\ldots.
\end{equation}
In the variable $k$ the integral is $\int_0^{1/3}k\,dk/((1+k)(1+H(k)))+\int_{1/3}^1k(1-\beta k)\,dk/(1+H(k))$, where $H(k)=k^2D(1/k)-1$; with $\omega_0$ in place of $\omega$ one gets $1.4942\ldots$.
\end{proof}

\section{Formal verification and computations}

The upper bound $\sqrt e/2$ for $F$ and for $F_4$ (Sections~3 and~4) and Propositions~2.1 and~5.1 have been verified in Lean~4 with Mathlib, as well as the statements about $\Psi$ after Proposition~5.1 (except the conclusion about the bound). For Proposition~5.1 the inequalities of the packing are checked by the Lean kernel itself. The lower bound has been verified under the assumption that for every $\eps>0$ and every large $y$ there is a prime in $[(1-\eps)y,y]$, a consequence of the prime number theorem that is used as a hypothesis. The formal proofs contain no unproved steps and use only the standard axioms of Lean. They differ from the text in details: the windows are replaced by finitely many cells on a logarithmic scale, the integral by a telescoping sum, and Singer’s sets by Ruzsa’s. In Proposition~5.1 the numbers $y_i$ move linearly through their intervals, and the Cauchy--Schwarz inequality is replaced by $1/q\ge2\tau-\tau^2q$ with rational multipliers, so that only whole numbers occur. The Lean files, the packing and the programs are published on Zenodo, doi:\href{https://doi.org/10.5281/zenodo.24715557}{10.5281/zenodo.24715557}, with instructions for running them \cite{Zen}.

Two independent programs tested the inequalities on examples. For the sets of Proposition~2.1 built from Singer’s difference sets with $n=12$, $32$, $62$, $102$, $152$ the least gap between products is $1.08$, $1.18$, $1.01$, $1.05$, $1.02$, and $n/x$ is $0.542$, $0.457$, $0.451$, $0.439$, $0.437$.

Section~6 is not in Lean. Two independent programs, one of them written by Codex (OpenAI, Astra 6.2), computed the least distance between the products of the sets of Section~6.1 for 15 primes $5\le p\le419$. For the set of Proposition~6.1, with $n$ chosen so that equality holds in its condition, it lies between $1.0115$ and $1.1386$; for the unsheared set of Remark~(1), with $p=n^2/(2e)$, between $1.0334$ and $1.2846$.

Proposition~5.2 and Section~6.3 are not in Lean either. Codex wrote a program that checks the final inequality of Proposition~5.2 and the bound $C_1<1.49271$ in exact rational arithmetic, with rational bounds for $e$, $\pi$ and $\log500$. A second program, by Claude, recomputed $Q(1/500)$, $D(1/500)$, $P_{\fs}(1/500)$, $B_{1/500}$ and the integrals \eqref{eq:61} and \eqref{eq:63} by numerical integration, in two different variables for \eqref{eq:63}, and checked the inequalities of Lemmas~6.2 and~6.5 on grids.

Lemma~5.3 and Propositions~5.5 and~5.6 are not in Lean. Two programs check the 2,818,750 inequalities of the proof of Lemma~5.3 and the final constants of Propositions~5.5 and~5.6 in exact rational arithmetic. The first, written by Codex, bounds $e^u-1-u$ below by $u^2(3+u)/6$ and finds a least margin of $0.002062$; the second, by Claude, uses rational bounds for $e^u$ and finds $0.002154$, and it also passes with $N=200$ (least margin $0.001491$). Both take $Q(1/500)>2.7231$ and $D(1/500)<0.3671$ from Proposition~5.2; the second also checks these two bounds with rational bounds for $e$ and $\log500$.

The packing of Proposition~5.1 was found by simulated annealing. Its numbers $e_b$ are multiples of $10^{-4}$, and the numbers $s_i$ and $L=2412.843054$ are multiples of $10^{-6}$, so all inequalities are inequalities between whole numbers. One program checked them for all pairs in all copies that are close enough to matter, and computed $C>0.79687$ with rational lower bounds for the logarithms and square roots. Two other programs, which share only the data, confirmed both; one of them, written by Codex, encloses $C$ between $0.79687885076868$ and $0.7968788507687$.

\section{Open problems}

Numbered results and sections below refer to this paper.

\begin{problem}
Let $F(x)$ be the largest number of real numbers in $[1,x]$ whose products of two, squares included, are pairwise at least $1$ apart. Does $\lim F(x)/x$ exist, and what is its value? Erdős asked this \cite[p.~102]{Er3}. Theorem~1.1 gives
\[ 1/\sqrt{2e}=0.4288\ldots\le\liminf F(x)/x\le\limsup F(x)/x<0.82359. \]
\end{problem}

\begin{problem}[upper bound]
Can the upper bound be lowered substantially? Propositions~5.2, 5.5 and~5.6 lower $\sqrt e/2=0.82436\ldots$ only to $0.82359$, using three consecutive ratios and the products as well. Proposition~5.1 and the remark after it show that an argument that uses only the spacing of the ratios cannot give a bound below $0.7978$.
\end{problem}

\begin{problem}[lower bound]
Is there a construction better than the lower bound $1/\sqrt{2e}$ of Theorem~1.1? In the construction of Proposition~2.1 the products near $x^2$ are about $e$ times farther apart than required.
\end{problem}

\begin{problem}[complex numbers]
Does $\lim G(n)/n^2$ exist, and what is its value? Theorem~1.2 gives $0.8165\ldots\le\liminf G(n)/n^2\le\limsup G(n)/n^2\le1.4922\ldots$.
\end{problem}

\begin{problem}[Gaussian integers]
What is the largest number of Gaussian integers $h$ with $|h|\le n$ whose products of two are all different? Erdős \cite[p.~67]{Er2} expected a result like the one for integers \cite{Er38,Er69}.
\end{problem}

\section*{Use of AI}

The author chose the problem, directed the work and is responsible for the correctness of the paper and for its claims of novelty. The following were produced with AI assistance. Claude (Anthropic) produced the proofs of all results (Theorem~1.1 with the upper bound $\sqrt e/2$, Propositions~2.1 and~5.1, Lemmas~3.1--4.4), the text of the paper, including Section~6, the programs of Section~7, including the simulated-annealing search that found the packing of Proposition~5.1, and the Lean~4 files. Codex (OpenAI, Astra 6.2) checked all proofs independently; it found a missing case in Proposition~2.1, which was closed; it proposed the argument after Proposition~5.1 that passes from a general weight $\psi$ to the nonincreasing $\Psi$, and the scope of the Farey comparison in Section~5; and it wrote one of the three programs that check the packing. For Section~6, Claude found the unsheared construction with the constant $1/(2e)$ (Remark~(1) in Section~6.1). Codex checked it, showed that $1/(2e)$ is best possible for that construction, and found the sheared construction of Proposition~6.1 and a first upper bound, $2.4783\ldots$, by an unweighted averaging (Remark~(3) in Section~6.2); it also wrote one of the two programs of Section~7 for Section~6. Claude checked these proofs by hand and the construction with its own program, and found the weighted averaging of Lemma~6.3 with the weight $\omega_0$, which gives $1.5544\ldots$. In a second review Codex found the product argument of Proposition~5.2, the rescaling after Proposition~5.1, the shorter proof of Lemma~4.4, the exact finite condition after Proposition~2.1, the change of the weight for small $y$ in Lemma~6.2, and Lemma~6.5 with its use in Section~6.3, which gives the upper bound of Theorem~1.2; it also wrote the rational check of Section~7 for these constants. Claude checked these proofs by hand and the constants with its own program. In a third contribution Codex found the three-ratio weight of Lemmas~5.3 and~5.4 and Propositions~5.5 and~5.6, and wrote one of the two programs of Section~7 that check them; Claude checked the proofs by hand and wrote the other program. The Lean proofs were checked by the Lean kernel (Section~7).

\end{document}